\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[a4paper,top=25mm,bottom=25mm,left=27mm,right=27mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{174359}
\usepackage[unicode,bookmarksopen=false,hypertexnames=false]{hyperref}
\hypersetup{colorlinks=true,urlcolor=ink,linkcolor=ink,citecolor=ink,pdfauthor={Zhennuo Xiang},pdftitle={Integral polynomials and randomized adaptive linear approximation}}
\allowdisplaybreaks[1]
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}

\newcommand{\U}{\mathcal U}
\newcommand{\A}{\mathcal A}
\newcommand{\F}{\mathcal F}
\newcommand{\PI}{\mathcal P_{\mathrm{int}}}
\newcommand{\PF}{\mathcal P_{\mathrm{fin}}}
\newcommand{\dr}{d_{\mathrm{ran}}}
\newcommand{\dn}{d_{\mathrm{non}}}
\newcommand{\ddet}{d_{\mathrm{det}}}
\newcommand{\dfix}{d_{\mathrm{cyl}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\one}{\mathbf{1}}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Integral polynomials and randomized\\[3pt] adaptive linear approximation\par}
\vspace{10pt}
{\large Zhennuo Xiang}\par
\vspace{3pt}
{\small Central University of Finance and Economics\par}
{\small\href{mailto:zhennuoxiang@gmail.com}{\texttt{zhennuoxiang@gmail.com}}}
\end{center}
\begin{abstract}
Let $X$ be a real Banach space. For a bounded uniformly continuous real function on its closed unit ball, we prove that the infimum of the worst-case expected absolute error over adaptive randomized linear measurement rules of arbitrary finite depth equals the uniform distance to the integral polynomials. The infimum is unchanged if all random measurements are chosen in advance. The corresponding deterministic error is the distance to the finite-type polynomials. The two distances agree for every such function exactly when $X$ contains no isomorphic copy of $\ell_1$. Otherwise the quotient of the two uniform closures contains a $1$-complemented isometric copy of $C[0,1]$, and a Lipschitz function with values in $[0,1]$ has randomized error zero and deterministic error $1/2$.
\end{abstract}
\noindent{\small\textit{2020 Mathematics Subject Classification.} Primary 46G25. Secondary 46B20, 41A65, 65Y20.\par}
\noindent{\small\textit{Key words.} Integral polynomials, Banach space geometry, randomized linear information, adaptive approximation, complemented subspaces.\par}
\section{Two distances on the unit ball}\label{intro}

A finite list of functionals on a real Banach space $X$ gives only a finite-dimensional image of its closed unit ball $B$. A randomized procedure may use a different list for every seed, and a later functional may depend on all earlier values. Which functions on $B$ can be recovered in this way with arbitrarily small worst-case expected error?

Hinrichs, Novak and Wo\'zniakowski \cite[Remark 7]{HNW} considered $x\mapsto\sum_i x_i^2$ on the unit ball of $\ell_1$. Averaging squares of random sign functionals recovers this quantity, whereas deterministic linear information leaves a positive error. The identity behind the example,
\[
   \sum_i x_i^2=\E\Big(\sum_i\varepsilon_i x_i\Big)^2
\]
for independent symmetric signs, suggests looking at integrals of powers of functionals. We show that these integrals describe the entire approximation class, even with adaptive choice of the functionals and merely measurable final decisions.

\subsection{The error model}
Write $K=B_{X^*}$ with the weak-star topology. All functionals used as measurements belong to $X^*$, with no bound on their norms. For a probability space $(S,\Sigma,\mu)$, a depth-zero rule is a measurable real function of the seed $\omega\in S$. Recursively, a rule of depth $n+1$ has the form
\begin{equation}\label{tree}
 A(\omega,x)=B_1((\omega,a_\omega(x)),x),
\end{equation}
where $a_\omega\in X^*$, each $\omega\mapsto a_\omega(x)$ is measurable, and $B_1$ is a depth-$n$ rule on $S\times\R$ with the product $\sigma$-algebra. Here the enlarged state is a measurable parameter space. Only the initial seed needs a probability law. This requires joint measurability in the seed and previous answers for each fixed test vector. A nonadaptive rule chooses all functionals from the seed alone and has a measurable decoder. A deterministic rule may use arbitrary choices at every history and an arbitrary terminal value.

Let $h:B\to\R$ be bounded and uniformly continuous for the norm. Define
\[
  \dr(h)=\inf_A\sup_{x\in B}\E\,|A(\omega,x)-h(x)| .
\]
The infimum ranges over the preceding randomized rules, each with a finite depth bound of its own. Define $\dn$ using nonadaptive randomized rules, $\ddet$ using deterministic rules with absolute error, and $\dfix$ using a fixed finite list and a continuous decoder on its entire Euclidean record space. We sample the seed after fixing the input. A shorter branch may be padded with zero measurements. A zero infimum need not be achieved at any finite depth. We compare infima over all depths, with no assertion about equal costs.

By scaling it suffices to treat $|h|\le1$. Projection onto $[-1,1]$ does not increase absolute error. We use it also at terminal histories that a rule never visits, so that every continuation takes values in $[-1,1]$. Formulas for rules are defined on $X$ and estimates for $h$ are used only on $B$.

\subsection{The polynomial spaces}
Let $\PF$ be the real algebra on $B$ generated by constants and restrictions of elements of $X^*$. Put
\[
 \PI=\operatorname{span}\left\{x\longmapsto
     \int_K \phi(x)^m\,d\nu(\phi)\ \middle|\ 
     m=0,1,\ldots,\ \nu\ \text{a regular Borel probability on } K\right\}.
\]
This is the usual scalar integral polynomial class with finite sums of degrees allowed. Positive and negative parts absorb signed measures. We take closures in the supremum norm on $B$ and write
$\F=\overline{\PF}$ and $\A=\overline{\PI}$. Both are subspaces of the bounded uniformly continuous functions. Each degree-$m$ generator for $m\ge1$ is $m$-Lipschitz there.

\begin{thm}\label{main}
For every real Banach space $X$ and every $h$ as above,
\begin{align}
 \dr(h)&=\dn(h)=\dist_\infty(h,\A),\label{raneq}\\
 \ddet(h)&=\dfix(h)=\dist_\infty(h,\F)=\tfrac12\Omega(h),\label{deteq}
\end{align}
where
\[
 \Omega(h)=\inf_{F,r}\ \sup\{ |h(x)-h(y)|:
 x,y\in B,\ |a(x-y)|<r\text{ for every }a\in F\}.
\]
Here $F\subset X^*$ is finite, possibly empty, and $r>0$.
\end{thm}

\begin{thm}\label{geom}
The following are equivalent.
\begin{enumerate}
\item $X$ contains no isomorphic copy of $\ell_1$.
\item $\F=\A$.
\item $\dr(h)=\ddet(h)$ for every bounded uniformly continuous real $h$ on $B$.
\end{enumerate}
If $X$ contains $\ell_1$, there exist a linear isometry
$J:C[0,1]\to\A/\F$ and a contraction $R:\A/\F\to C[0,1]$ with $RJ=I$.
In particular $JR$ is a norm-one projection. There is also a Lipschitz
$h:B\to[0,1]$ with $\dr(h)=0$ and $\ddet(h)=1/2$.
\end{thm}

\subsection{Relation to earlier work}
The polynomial side has a precise antecedent. Cilia and Guti\'errez
\cite[Theorem 2.3]{CG} characterized the absence of $\ell_1$ by weak continuity on bounded sets of integral polynomials. Their converse extends a diagonal polynomial on a copy of $\ell_1$ to the ambient space, using the extension theory in \cite{CL,CZ}. We give a positive quadratic extension by finite sign averages. Its constant positive value along a weakly null net supplies a whole interval of radial profiles in the quotient. The key step connecting this geometry to randomization is \eqref{raneq}.

Heinrich \cite{Heinrich} studies the locality of minimal errors for adaptive linear information. Kunsch, Novak and Wnuk \cite{KNW} give bounds for sequence space embeddings and a nonadaptive obstruction for noncompact linear operators. Colbrook \cite{Colbrook} obtains the exact floor $1/2$ for the inclusion $\ell_1\hookrightarrow\ell_\infty$ in an expected-budget model. That result concerns a vector-valued linear target and permits a different measurability convention. Here the target is scalar and can be nonlinear. Our argument averages along a short line, then replaces its starting point by a polynomially weighted finite grid. This reduces the depth even when the remaining decisions are discontinuous.

\section{Deterministic information}\label{detsection}
Suppose $b>\Omega(h)$ and choose $F,r$ for which the displayed oscillation is at most $b$. Set $Lx=(a(x))_{a\in F}$ with the maximum norm, taken as zero in the empty case. The decoder
\[
 g(z)=\sup_{x\in B}\{h(x)-b/2-(2/r)\norm{Lx-z}_\infty\}
\]
is finite and $2/r$-Lipschitz. Substitution of $y$ gives $g(Ly)\ge h(y)-b/2$. Terms with $\norm{Lx-Ly}_\infty<r$ are at most $h(y)+b/2$ by the choice of $F,r$. All other terms lose at least $2$, which suffices since $|h|\le1$. Thus $\dfix(h)\le\Omega(h)/2$. The closure of $L(B)$ is compact, so the real Stone--Weierstrass theorem approximates every continuous decoder there by polynomials in the coordinates. Conversely every finite-type polynomial admits such a decoder. This proves $\dfix(h)=\dist_\infty(h,\F)$.

Since $\ddet\le\dfix$, it remains to show that $\Omega(h)\le 2\ddet(h)$. To this end, let a deterministic rule have error at most $e$. If $\Omega(h)>2e$, choose $\gamma>0$ with $2e+4\gamma<\Omega(h)$. Direct the pairs $(F,n)$, $n\ge1$, by inclusion and increasing $n$. Choose $x_i,y_i\in B$ at index $i=(F,n)$ with
\[
 h(x_i)-h(y_i)>2e+4\gamma,\qquad
 |a(x_i-y_i)|<1/n\quad(a\in F).
\]
Choose $s\in(0,1)$ close enough to $1$ that scaling either input changes $h$ by less than $\gamma$. In the weak-star compact ball of $X^{**}$, pass to a subnet on which $sx_i$ converges to $z$. Then $sy_i$ has the same limit. Follow the finite rule by answering each query $a$ with $z(a)$. This fixes one list $a_1,\ldots,a_k$ and one output. Write $T$ for the corresponding record map. The vector $u=(z(a_j))_{j=1}^k$ lies in $T(X)$ because that finite-dimensional range is closed. Choose a continuous linear right inverse $S:T(X)\to X$ by lifting a basis. For $w=sx_i$ or $sy_i$, the correction $S(u-Tw)$ tends to zero. Eventually both corrected points lie in $B$, and the corrections change $h$ by less than $\gamma$. Both inputs now follow the chosen branch exactly. Their values differ by more than $2e$, a contradiction. This proves \eqref{deteq}.

\section{Elimination of adaptive measurements}\label{randomsection}

\subsection{Polynomial weights}
Call a scalarly measurable family $a_\omega\in X^*$ bounded in evaluations by $M>0$ if
\begin{equation}\label{cap}
 \text{for every }x\in X,\qquad
 |a_\omega(x)|\le M\norm{x}\quad\text{for almost every }\omega .
\end{equation}
The null set may depend on $x$. A polynomial weight $W(\omega,x)$ is formed by finitely many additions and multiplications from bounded measurable real functions of $\omega$ and evaluations satisfying \eqref{cap}. For each weight there is $K_0>0$ such that for each fixed $x,y\in B$, almost surely,
\begin{equation}\label{weight}
 |W(\omega,x)|\le K_0,\qquad
 |W(\omega,x)-W(\omega,y)|\le K_0\norm{x-y}.
\end{equation}
Indeed, for products the identity $pq-p'q'=p(q-q')+(p-p')q'$ gives the assertion from the bounds for the two factors. The linear case uses \eqref{cap} at $x-y$.

\begin{lem}\label{weightlem}
The functions $\E W(\omega,\cdot)$, over all probability spaces and polynomial weights, are exactly the integral polynomials. In particular $\PI$ is an algebra.
\end{lem}
\begin{proof}
A generator of $\PI$ is obtained by taking the evaluation row $\phi\in K$. Sums and products of expectations can be taken on product probability spaces, with independent seeds for the two factors. All integrals exist since each weight is essentially bounded at every fixed input.

For the converse, a product of $m$ linear evaluations is a linear combination of $m$th powers of their sums. Indeed the alternating sum of $(\sum_{j\in E}u_j)^m$ over all subsets $E\subset\{1,\ldots,m\}$ with sign $(-1)^{m-|E|}$ equals $m!\prod_j u_j$ by the multinomial formula. Sums of rows obey \eqref{cap}. Every bounded coefficient $c$ is the difference of two bounded coefficients at least $1$, by adding and subtracting a sufficiently large constant. It therefore suffices to represent $\E[c(\omega)a_\omega(x)^m]$ with $c\ge1$.

Fix a finite set $D\subset X$. On its finite-dimensional span take a countable dense subset and intersect the full-measure sets in \eqref{cap} for that subset. Continuity and Hahn--Banach give, for almost every $\omega$, some $\phi\in K$ satisfying $a_\omega(x)=M\phi(x)$ simultaneously for $x\in D$. No measurable choice of $\phi$ is needed. On the span in $C(K)$ of $1$ and the functions $f_x(\phi)=(M\phi(x))^m$ define
\[
 L\left(b+\sum_{j=1}^k d_j f_{x_j}\right)
   =\frac{\E[c(\omega)(b+\sum_{j=1}^k d_j a_\omega(x_j)^m)]}{\E c}.
\]
The finite-set assertion bounds this value in absolute value by the supremum norm, proving well-definedness and contractivity. Extend $L$ to $C(K)$ by Hahn--Banach. The extension takes $1$ to $1$, hence is positive since $\norm{\norm{f}_\infty 1-f}_\infty\le\norm{f}_\infty$ for $f\ge0$. The Riesz representation theorem yields a regular Borel probability $\nu$ on $K$. Evaluation at $f_x$ gives the required representation with coefficient $M^m\E c$.
\end{proof}

\subsection{A short direction and a finite grid}
\begin{lem}\label{pivot}
Let $a$ be a scalarly measurable row and $\eta,\delta>0$. There is $v$ with $\norm v<\delta$ such that
\begin{equation}\label{miss}
 \mu\{a_\omega(v)=0,\ a_\omega(x)\ne0\}<\eta
 \quad (x\in X).
\end{equation}
For $b_\omega=a_\omega/a_\omega(v)$, defined as zero when the denominator vanishes, there are a measurable $S_0$ of probability less than $\eta$ and an $M>0$ such that $g=\one_{S_0^c} b$ satisfies \eqref{cap}.
\end{lem}
\begin{proof}
Choose $v$ within $\eta$ of maximizing the probability of $a_\omega(v)\ne0$ and rescale by a positive constant to make it short. For fixed $x$, the indicators of $a_\omega(v+x/n)\ne0$ converge to that of $\{a_\omega(v)\ne0\}\cup\{a_\omega(x)\ne0\}$. Taking expectations proves \eqref{miss}.

For each positive integer $m$ choose a measurable hull $H_m$ of $G_m=\{\norm{b_\omega}\le m\}$, so $\mu(H_m)=\mu^*(G_m)$ and $G_m\subset H_m$. Such a hull is the intersection of measurable covers approaching the outer measure. Every $\omega$ belongs to all sufficiently large $H_m$, since $b_\omega$ is continuous. Choose $M$ with $\mu(H_M^c)<\eta$ and take $S_0=H_M^c$. For each $x$, the measurable subset of $H_M$ where $|b_\omega(x)|>M\norm x$ misses $G_M$ and has measure zero by minimality of the hull.
\end{proof}

\begin{lem}\label{grid}
For $M,\eta>0$ there is a finite nonempty family of points $z_j\in[-M,M]$ and real polynomials $p_j$ such that for $|r|\le M$,
\[
 p_j(r)\ge0,\quad\sum_j p_j(r)=1,\quad
 \sum_j p_j(r)|z_j-r|\le\eta .
\]
\end{lem}
\begin{proof}
Take $N$ independent signs times $M$ with $\Pr(\pm M)=(M\pm r)/(2M)$ and index the $2^N$ outcomes by $j$. Their probabilities are polynomials in $r$. The sample mean $z_j$ has expectation $r$ and variance at most $M^2/N$. Choose $N$ large and apply Cauchy--Schwarz.
\end{proof}

\subsection{Reduction by one measurement}
For a measurable $f:\R\to[-1,1]$ and $d\in\R$,
\begin{equation}\label{shift}
 \left|\int_0^1 f(t+d)\,dt-\int_0^1 f(t)\,dt\right|\le 2|d|
\end{equation}
by the length of the symmetric difference of the intervals. This estimate will apply to the entire continuation, regardless of its discontinuities.

\begin{prop}\label{reduce}
Suppose a polynomial weight $W$ and a depth-$n$ rule $A$ with values in $[-1,1]$ satisfy
\[
 \sup_{x\in B}|\E[W(\omega,x)A(\omega,x)]-h(x)|\le e.
\]
For every $\eps>0$ there is a $P\in\PI$ with $\norm{P-h}_\infty\le e+\eps$.
\end{prop}
\begin{proof}
We induct on $n$. At depth zero the output is a bounded measurable coefficient, so Lemma~\ref{weightlem} applies. Assume \eqref{tree} and a bounded continuation. Let $K_0$ be as in \eqref{weight} and set $\eta=\eps/(30K_0)$. Choose $0<s<1$ and $\delta>0$ so that for all $x\in B$ and $\norm u<\delta$,
\[
 sx+u\in B,\qquad |h(sx+u)-h(x)|<\eps/4 .
\]
This follows by taking $1-s$ small and $\delta<1-s$. Apply Lemma~\ref{pivot} with length bound $\min(\delta,\eta)$, and then Lemma~\ref{grid} to $M,\eta$.

For $y=sx$ average along the segment $y+tv$, $0\le t\le1$, keeping the weight fixed at $y$. The resulting average
\[
 H(y)=\E_\omega \int_0^1 W(\omega,y)A(\omega,y+tv)\,dt
\]
satisfies
\begin{equation}\label{frozen}
 |H(sx)-h(x)|\le e+\eps/4+K_0\norm v.
\end{equation}
Indeed, at each fixed $t$ replacing the weight at $y+tv$ by the weight at $y$ costs at most $K_0\norm v$. The rule is jointly measurable along this segment by induction on \eqref{tree}, since any row evaluated at $y+tv$ is the sum of its evaluations at $y$ and $v$ with coefficients $1,t$. Thus Fubini applies. This reasoning requires only the separate almost sure bounds in \eqref{weight}.

Independently of $\omega$, draw a uniform index $j$ among the $m$ grid points and a uniform $t\in[0,1]$. Define the new rule and weight by
\begin{align*}
 A'(\omega,j,t,x)&=B_1\big((\omega,(t+z_j)a_\omega(v)),
                       y+(t+z_j-b_\omega(y))v\big),\\
 W'(\omega,j,t,x)&=m W(\omega,y)p_j(g_\omega(y)).
\end{align*}
The weight is polynomial by expanding the finite choice of $j$ with indicator coefficients. The new rule has one fewer measurement. In fact, a continuation query $\lambda$ on the new vector requires only the row
$s(\lambda-\lambda(v)b_\omega)$ at $x$. Its remaining offset $(t+z_j)\lambda(v)$ is known from the state. Updating the simulated history in this way preserves scalar measurability at every stage.

Fix $x$. Outside $S_0$ and the exceptional event in \eqref{miss} for $y$, we have $r=g_\omega(y)=b_\omega(y)$ and $a_\omega(y)=r a_\omega(v)$. Hence the simulated output equals
$A(\omega,y+(t+z_j-r)v)$. For almost every such $\omega$ we have $|r|\le M$. The estimate \eqref{shift} and Lemma~\ref{grid} bound the difference of the conditional averages, including the weight, by $2K_0\eta$. On the exceptional union of probability at most $2\eta$, the average over $j,t$ and the original segment average are each bounded in modulus by $K_0$ since the weights $p_j(g_\omega(y))$ are nonnegative and sum to one almost surely. Therefore
\[
 \big|\E[W'A']-H(sx)\big|\le 6K_0\eta .
\]
Together with \eqref{frozen} this gives error at most $e+\eps/2$. Apply the induction hypothesis with the remaining $\eps/2$.
\end{proof}

\begin{proof}[Proof of \eqref{raneq}]
Taking $W=1$ converts a risk bound into a bound on the bias by $|\E A-h|\le\E|A-h|$. Proposition~\ref{reduce} gives $\dist_\infty(h,\A)\le\dr(h)$. Conversely represent $P\in\PI$ as $\E W$ by Lemma~\ref{weightlem}. At each $x\in B$ the average of $N$ independent copies has mean $P(x)$ and variance at most $K_0^2/N$. Its expected absolute deviation is at most $K_0/\sqrt N$, uniformly in $x$. All rows of these copies can be chosen before seeing any answers. The coefficients are measurable functions of the seed, and the operations on the values are continuous. Projection of the estimate onto $[-1,1]$ preserves the bound relative to $h$. Thus $\dn(h)\le\norm{P-h}_\infty$ on letting $N$ grow. Use $\dr\le\dn$ and take the infimum over $P$.
\end{proof}

\section{Geometry of the two closures}\label{geometry}

\subsection{When the closures coincide}
Assume first that $X$ contains no isomorphic copy of $\ell_1$. For a regular probability $\nu$ on $K$, let $T:X\to L_1(\nu)$ be given by $(Tx)(\phi)=\phi(x)$. By Rosenthal's theorem \cite{Rosenthal} every sequence in $B$ has a weakly Cauchy subsequence. Its evaluations are pointwise Cauchy on $K$ and bounded by one. Dominated convergence gives convergence in $L_1(\nu)$, so $T(B)$ is relatively compact.

For $\alpha>0$ the compact closure of $T(2B)$ admits a finite $\alpha$-net $(v_j)$. Pick $\lambda_j\in B_{L_1(\nu)^*}$ with $\lambda_j(v_j)=\norm{v_j}_1$. If $x,y\in B$ and $|(\lambda_j T)(x-y)|<\alpha$ for every $j$, pick $v_j$ within $\alpha$ of $T(x-y)$. Then $\norm{v_j}_1\le 2\alpha$ and $\norm{T(x-y)}_1\le3\alpha$. For $m\ge1$ this gives
\[
 \left|\int_K\big(\phi(x)^m-\phi(y)^m\big)\,d\nu(\phi)\right|
 \le m\norm{T(x-y)}_1\le 3m\alpha .
\]
Thus $\Omega$ vanishes on each generator, and on finite sums by taking unions of the finite tests. By \eqref{deteq}, $\A\subseteq\F$. The reverse inclusion follows by scaling linear functionals, using point masses and applying Lemma~\ref{weightlem}.

\subsection{A quadratic form on a weakly null net}
Suppose now that $X$ contains an isomorphic copy of $\ell_1$. Take the images $u_i$ of its unit vectors under an embedding scaled so that $\norm{u_i}\le1/2$. For some $c>0$ and all finitely supported real $(b_i)$ we have
$\norm{\sum_i b_i u_i}\ge c\sum_i|b_i|$.

\begin{lem}\label{ray}
There exist an integral quadratic form $q$, a number $0<\tau\le1$, and a weakly null net $(w_i)$ in $B$ such that $0\le q\le1$ on $B$ and $q(w_i)=\tau$ for every $i$.
\end{lem}
\begin{proof}
For each sign vector $\sigma\in\{-1,1\}^n$ prescribe
$\phi_\sigma(u_j)=c\sigma_j$ for $1\le j\le n$. The lower estimate makes this a functional of norm at most one on the span, so Hahn--Banach extends it to an element of $K$. Put equal mass on the $2^n$ choices, counted with multiplicity. For distinct $j,k\le n$ the mean of $\phi(u_j-u_k)^2$ is $2c^2$ by flipping one sign. In the compact space of regular probability measures on $K$ take a cluster subnet as $n$ tends to infinity. Compactness follows by the Riesz representation theorem and weak-star compactness in $C(K)^*$. Each test $\phi\mapsto\phi(x)^2$ is continuous, so the limiting law $\nu$ gives
\[
 q(x)=\int_K\phi(x)^2\,d\nu(\phi),\qquad q(u_j-u_k)=2c^2\quad(j\ne k).
\]
For each finite $F\subset X^*$ and $n\ge1$ two distinct $u_j,u_k$ have records within $1/n$ coordinatewise, by total boundedness in finite dimensions. Their difference $w_{F,n}$ lies in $B$. Ordered as in Section~\ref{detsection} these differences converge weakly to zero. Set $\tau=2c^2$.
\end{proof}

Since $\A$ is a closed unital algebra, the Weierstrass theorem puts every continuous function of $q|_B$ in $\A$. In particular $h(x)=\min(1,q(x)/\tau)$ belongs to $\A$, is $2/\tau$-Lipschitz and takes values in $[0,1]$. It has $h(0)=0$ and $h(w_i)=1$. Thus $\Omega(h)=1$ and Theorem~\ref{main} gives the stated errors. The constant $1/2$ attains the deterministic bound. This proves the equivalences in Theorem~\ref{geom}.

\subsection{A contractive retraction}
Write $I=[0,1]$. Fix an ultrafilter $\U$ on the index set containing all tails of the net in Lemma~\ref{ray}. Define
\[
 (Tf)(s)=\lim_{i\to\U} f(sw_i)\quad(f\in\A),\qquad
 (Lg)(x)=g\!\left(\min\{1,\sqrt{q(x)/\tau}\}\right)\quad(g\in C(I)).
\]
The ultralimit exists by boundedness. The functions $s\mapsto f(sw_i)$ have a common modulus of continuity because $\norm{w_i}\le1$ and $f$ is uniformly continuous. Thus $T$ maps into $C(I)$ and is a linear contraction. For a finite-type polynomial the trace is constant by weak convergence, hence $T(\F)$ consists of constants. The preceding continuous functional calculus gives $L:C(I)\to\A$ with $\norm L\le1$. Homogeneity gives $q(sw_i)=s^2\tau$, so $TL$ is the identity.

To eliminate constants put
\[
  \rho(s)=\min(1,3\min(s,1-s)),\qquad
  \theta(s)=\max(-1,\min(1,3-6s)).
\]
The maps $Ug(s)=\theta(s)g(\rho(s))$ and
$Dg(s)=(g(s/3)-g(1-s/3))/2$ are linear contractions of $C(I)$.
The two arguments have the same $\rho$-value $s$ and opposite $\theta$-values $1,-1$. Thus $DU=I_{C(I)}$ and $D$ kills the constants. If $\pi:\A\to\A/\F$ is the quotient map, take
\[
    J=\pi LU,\qquad R(\pi f)=DTf .
\]
The second map is well defined and contractive since $\norm{DTf}\le\norm{f-a}_\infty$ for every $a\in\F$. Now $RJ=I_{C(I)}$, so $\norm g\le\norm{Jg}\le\norm g$. This completes the proof of Theorem~\ref{geom}.

\section*{Use of artificial intelligence}
Zhennuo Xiang selected the research direction and requested a study of earlier work and formal verification. OpenAI Codex developed the mathematical arguments, searched the literature, drafted both language versions, and wrote and tested the Lean code.

\section*{Formalization}
The accompanying Lean 4 development uses Mathlib. In the namespace \texttt{LinearInfo}, the principal declarations are \texttt{distance\_formulas}, \texttt{banach\_criterion}, \texttt{distance\_witness}, \texttt{closure\_eq} and \texttt{complemented\_curves}. The distance statements use targets bounded by one on the ball and continuous functions on the full finite record space for fixed information. The nonadaptive upper bound uses a subclass with continuous arithmetic postprocessing. For spaces containing no copy of $\ell_1$, the formalization also gives a direct elimination argument by weakly close pairs.

\end{document}